\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,xcolor,tikz}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{titlesec}
\usepackage{graphicx}
\definecolor{ink}{HTML}{202A34}
\definecolor{teal}{HTML}{235C65}
\definecolor{muted}{HTML}{606A73}
\definecolor{tileA}{HTML}{D9E7EF}
\definecolor{tileB}{HTML}{DDE9D9}
\definecolor{tileC}{HTML}{E9E0EF}
\definecolor{tileD}{HTML}{EAE4D8}
\definecolor{hole}{HTML}{E6BB73}
\definecolor{pale}{HTML}{EAF1F1}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Rectangle Breaking in Square Grids: An Exact Formula via Local Obstructions and Periodic Constructions},pdfauthor={F. D. W. H. K. in DIALOGUE},pdflang={en}}
\titlespacing*{\section}{0pt}{1.55ex plus .25ex minus .15ex}{0.65ex plus .1ex}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\title{Rectangle Breaking in Square Grids\\[.6ex]
\large An Exact Formula via Local Obstructions and Periodic Constructions}
\author{F. D. W. H. K.\enspace\enspace\textit{in}\enspace\enspace D\kern0.141em I\kern0.141em A\kern0.141em L\kern0.141em O\kern0.141em G\kern0.141em U\kern0.141em E}
\date{11 December 2026\\[.5ex]{\small DRAFT}}
\begin{document}

\maketitle

\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{D\'epos\'e le 11 décembre 2026}.\\
  Aventures \textit{et} Side Quests.
};
\end{tikzpicture}

\begin{abstract}
Let $a(n)$ be the minimum number of unit edges whose removal destroys every axis-parallel rectangular outline in an $n\times n$ square grid of unit cells. We give a constructive evaluation of $a(n)$ for every positive integer $n$. A component-counting bound, strengthened by an odd-side obstruction for L-trominoes, provides necessity. A local sufficient condition for rectangle-freeness then reduces the upper bound to six explicit periodic templates and eleven finite base boards. The templates are certified by fixed finite checks, independent of the size of the expanded board. The result is $a(n)=1+\lfloor 2n^2/3\rfloor+\mathbf{1}_{\{n>1,\,\gcd(n,6)=1\}}$. All templates, figures and verification procedures are supplied. No infeasibility certificate from the construction search is needed. The argument concerns the square-grid specialization of rectangle elimination, rather than square-only elimination or general rectangular grids.
\end{abstract}

\par\medskip
\noindent\begin{minipage}{\linewidth}
\centering
\IfFileExists{Gardner_Mathematical_Carnival_p120.png}{%
  \includegraphics[width=0.85\linewidth]{Gardner_Mathematical_Carnival_p120.png}%
}{%
  \parbox[c][0.22\textheight][c]{0.85\linewidth}{\centering\small\emph{Historical excerpt omitted in this source-only build. See the deposited illustrated PDF.}}%
}\par
\smallskip
{\small Gardner's statement of the rectangle-killing problem and Figure 63, \\from \emph{Mathematical Carnival} (1975; 1977 edition), p.~120.\par}
\end{minipage}
\par
\clearpage

\section{Introduction}\label{sec:intro}
A matchstick grid gives two distinct planar elimination problems. In the first, the aim is to break all square perimeters; in the second, every rectangle, including a square, must be broken. Gardner's \emph{Mathematical Carnival} discusses both \cite[pp.~118--120]{gardner}. The square-only problem has the solution $\mu(1)=1$ and $\mu(n)=\lceil n^2/2\rceil+1$ for $n\ge2$, with constructions based on dominoes. The rectangular companion excludes a surviving $1\times2$ perimeter and naturally leads to L-trominoes. Gardner credits David Bienenfeld, John W. Harris, Matthew Hodgart and William Knowlton with this observation and records the rectangle-breaking values for $2\le n\le12$. The latter problem, with $a(1)=1$, is recorded as OEIS \href{https://oeis.org/A178464}{A178464} \cite{oeis}.

Dreyer and Biedl's 1997 technical report treats both versions \cite{db}. For the square-only problem it reports exact results for all square-board orders and for certain nonsquare boards. Niu and Tang use $S(n,m)$ for the minimum number of deletions destroying all rectangular outlines of an $n\times m$ cell grid \cite{ntconf,ntjournal}; thus $a(n)=S(n,n)$. Their journal introduction attributes to Dreyer--Biedl an upper bound of $2nm/3+4(n+m)/3+2$. Their preliminary and journal papers develop periodic sampling, binary decomposition and hybrid constructions. For $n\ge32$ the accessible abstracts give, respectively,
\begin{equation*}
 S(n,n)\le \frac{2n^2}{3}+\frac{40\sqrt2}{3}\sqrt n+3,
 \qquad S(n,n)\le \frac{2n^2}{3}+4\sqrt n+\frac13.
\end{equation*}
The journal preview also reports exact results for narrow grids and square grids of power-of-two order. These bounds and results concern the more general rectangle-elimination program; the present paper treats only its square-grid specialization. The historical problem also has a separate dimensional continuation: Clarke \cite{clarke} extends square elimination to cube boundaries in three dimensions. His target family and boundary convention are different from those considered here.

\section{Definition and main result}
Write $G_n$ for the lattice graph on $\{0,\ldots,n\}^2$, with an edge between two vertices at unit horizontal or vertical distance. Its $n^2$ unit cells are bounded by $2n(n+1)$ edges. For each pair of distinct horizontal lines and each pair of distinct vertical lines, the corresponding four sides form a rectangle $R$. There are $\binom{n+1}{2}^2$ such outlines. A set $D\subseteq E(G_n)$ is \emph{rectangle-eliminating} if $D\cap\partial R\ne\varnothing$ for every $R$. Define
\[
 a(n)=\min\{\,|D|:D\subseteq E(G_n),\ D\text{ rectangle-eliminating}\,\}.
\]
Only unit edges are removable in this definition. Larger straight segments would constitute a different optimization problem.

\begin{theorem}[Exact square-grid value]\label{thm:main}
For every integer $n\ge1$,
\begin{equation}\label{eq:main}
\boxed{a(n)=1+\left\lfloor\frac{2n^2}{3}\right\rfloor+
\mathbf{1}_{\{n>1,\,\gcd(n,6)=1\}}.}
\end{equation}
Equivalently, set
\begin{equation}\label{eq:e}
 e(n)=\begin{cases}
 1,&n=1\text{ or }n\equiv2,4\pmod6,\\
 3,&n\equiv0,3\pmod6,\\
 4,&n>1,\ n\equiv1,5\pmod6.
 \end{cases}
 \qquad a(n)=\frac{2n^2+e(n)}{3}.
\end{equation}
\end{theorem}
The proof has two independent parts. Sections~\ref{sec:lower} and \ref{sec:local} establish necessary and sufficient geometric conditions. Sections~\ref{sec:periodic}--\ref{sec:checks} supply constructions attaining the bound for every order. The complete finite data are in Appendices~\ref{app:templates} and \ref{app:bases}; the proof is constructive, with a fixed finite verification component.

\section{Necessity}\label{sec:lower}
\begin{proposition}[Component bound]\label{prop:lower}
For all $n\ge1$,
\begin{equation}\label{eq:lower}
 a(n)\ge L(n):=1+\left\lfloor\frac{2n^2}{3}\right\rfloor.
\end{equation}
\end{proposition}
\begin{proof}
Suppose $D$ is rectangle-eliminating, with $d=|D|$. Form an auxiliary multigraph on the $n^2$ unit cells and one exterior vertex. Each deleted grid edge supplies an auxiliary edge joining the two incident regions; a deleted boundary edge joins its incident cell to the exterior vertex. Adding $d$ auxiliary edges to $n^2+1$ isolated vertices leaves at least $n^2+1-d$ connected components.

Every component not containing the exterior has at least three cells. A component of one cell, or of two edge-adjacent cells, would have an intact rectangular perimeter: a deleted edge on that perimeter would join the component to another one. At least one cell lies in the exterior component, since otherwise the outer square remains intact. Thus the components other than the exterior occupy at most $n^2-1$ cells, and their number is at least $n^2-d$. Hence
\[
 3(n^2-d)\le n^2-1,\qquad d\ge\left\lceil\frac{2n^2+1}{3}\right\rceil=L(n).
\]
The last equality follows from $n^2\equiv0,1\pmod3$.
\end{proof}
The ordinary lower bound is the sequence OEIS A194069. Its equality case contains further information.

\begin{lemma}[Odd-side obstruction]\label{lem:odd}
Adapted from Reid \cite[Proposition~3.2(a), Fig.~3.3]{reid}. Suppose a side of a rectangular cell board has odd length and every cell along that side belongs to an L-tromino in a partition of the board into L-trominoes and singleton cells. Then two of the L-trominoes fill a $2\times3$ rectangle, up to rotation.
\end{lemma}
\begin{proof}
Every L-tromino meeting the side covers one or two of its cells, so some tile covers exactly one. Rotate and reflect the board locally so that the side is at $y=0$ and the tile $A$ comprises $(0,0),(0,1),(1,1)$, with $y$ directed into the board. The side cell $(1,0)$ belongs to a second L-tromino $B$. Its neighbors to the left and below are occupied by $A$, and its upper neighbor is outside the board. It must therefore connect to $(2,0)$; the only possible third cell completing an L is $(2,1)$. If either required cell is unavailable the assumed partition is impossible. Otherwise the two tiles fill the indicated rectangle. Figure~\ref{fig:forcing} illustrates the forcing.
\end{proof}
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=8mm,y=-8mm,line cap=round]
\fill[tileA] (0,0) rectangle (1,2);\fill[tileA] (1,1) rectangle (2,2);
\draw[ink,thick] (0,0)--(1,0)--(1,1)--(2,1)--(2,2)--(0,2)--cycle;
\draw[muted,dashed] (1,0) rectangle (2,1);
\draw[ink] (-.15,0)--(3.1,0);\node at (.5,.5){$A$};\node at (1.5,.5){$?$};
\node[anchor=south,font=\small] at (1.5,-.2){Odd side};
\draw[->,thick,muted] (3.4,1)--(4.5,1);
\begin{scope}[shift={(5,0)}]
\fill[tileA] (0,0) rectangle (1,2);\fill[tileA] (1,1) rectangle (2,2);
\fill[tileB] (1,0) rectangle (3,1);\fill[tileB] (2,1) rectangle (3,2);
\draw[ink,thick] (0,0) rectangle (3,2);\draw[ink] (1,0)--(1,1)--(2,1)--(2,2);
\node at (.5,.5){$A$};\node at (2.5,.5){$B$};
\node[anchor=south,font=\small] at (1.5,-.2){Forced pair};
\end{scope}
\end{tikzpicture}
\caption{A tromino meeting a side in one cell forces a complementary L-tromino, unless the prescribed cells are unavailable. The union has a rectangular perimeter.}\label{fig:forcing}
\end{figure}

\begin{proposition}[Strengthened bound]\label{prop:odd}
If $n>1$ and $\gcd(n,6)=1$, then $a(n)\ge L(n)+1$.
\end{proposition}
\begin{proof}
Here $n$ is odd and $n^2\equiv1\pmod3$. Let $b$ be the number of components not containing the exterior and $s$ the total number of cells in these components. If $d=L(n)$, the proof of Proposition~\ref{prop:lower} gives
\[
 n^2-1=3(n^2-d)\le 3b\le s\le n^2-1.
\]
Hence all inequalities are equalities. In particular, $s=n^2-1$ and $s=3b$. Exactly one cell belongs to the exterior component; it is a boundary cell. Each other component consists of exactly three connected cells. A straight triple would have an intact $1\times3$ outline, so every bounded component is an L-tromino.

Choose a side of the board avoiding the unique exterior cell. The side has odd length. Lemma~\ref{lem:odd} gives two L-tromino components forming a rectangle. All edges on their union's perimeter separate distinct auxiliary components (or meet the exterior), so none belongs to $D$. This contradicts rectangle-freeness. Thus $d=L(n)$ is impossible.
\end{proof}
Propositions~\ref{prop:lower} and \ref{prop:odd} establish the right-hand side of~\eqref{eq:main} as a lower bound for every $n$. In particular, the one-unit gaps over $L(n)$ at Gardner's orders $5,7,11$ follow from the same obstruction. It is essential that we forbid rectangles: domino components are not admissible here.

\section{A local sufficiency criterion}\label{sec:local}
The upper-bound problem can be reduced to a finite set of geometric conditions. Partition the board into L-trominoes and $e>0$ single cells on the boundary. Delete the two shared internal edges of each L-tromino and exactly one exterior edge of each singleton. No other edges are deleted. In the auxiliary graph the L-trominoes are separate components, and the singletons lie in the component of the exterior. There are $(n^2-e)/3$ trominoes and the construction costs
\begin{equation}\label{eq:cost}
 d=2\frac{n^2-e}{3}+e=\frac{2n^2+e}{3}.
\end{equation}
This is a construction count; it does not assert that every optimum has this particular component structure.

\begin{lemma}[Local sufficiency]\label{lem:suff}
For a partition and deletion rule as above, suppose (i) no interior horizontal or vertical grid line contains five consecutive retained unit edges; and (ii) no two L-trominoes together form a $2\times3$ or $3\times2$ rectangle. Then the deletion set is rectangle-eliminating.
\end{lemma}
\begin{proof}
The full board's perimeter has an exterior deletion. For $n>4$, any other rectangle of full width or full height would have an interior side of length $n$, forbidden by (i). Every remaining rectangle has an interior horizontal side and an interior vertical side; if its perimeter survives, both dimensions are at most four. For $n\le4$, the size restriction is automatic.

An intact rectangle has no deleted edge on its perimeter. Consider the rectangular set of enclosed cells. The three cells of each L-tromino are connected in the auxiliary graph by its two deleted internal edges. If the enclosed set contained a nonempty proper subset of an L-tromino, one of these deleted grid edges would lie on the rectangle's perimeter, a contradiction. Nor can the enclosed set contain an opened singleton, since its deleted exterior edge would lie on the perimeter.

The enclosed set is therefore a union of entire L-trominoes. Its area is divisible by three. If both side lengths were even, they would belong to $\{2,4\}$ and their product could not be divisible by three. Thus there is an odd side. Lemma~\ref{lem:odd}, now applied within this rectangle, forces a complementary pair, contrary to (ii).
\end{proof}
This criterion avoids testing all $\binom{n+1}{2}^2$ outlines. It suffices to verify the tiling, the interior runs of length five, and the local complementary-pair exclusion.

\section{Periodic constructions}\label{sec:periodic}
To attain the lower bound it is enough to realize the above construction with $e=e(n)$ from~\eqref{eq:e}. Three different exterior-cell counts suffice, but the explicit constructions are organized into the six residue classes modulo six.

\subsection{Elbow encoding}
Use cell coordinates $(x,y)$, with $x$ rightward and $y$ downward, and the alphabet $\{\texttt{N,E,S,W,.,o}\}$. A letter is placed at the elbow of an L-tromino; the vectors of its two arms are
\[
\begin{array}{c|cc}
\texttt{N}&(0,-1)&(1,0)\\
\texttt{E}&(1,0)&(0,1)\\
\texttt{S}&(0,1)&(-1,0)\\
\texttt{W}&(-1,0)&(0,-1)
\end{array}
\]
A dot denotes a cell covered by an arm. The symbol \texttt{o} denotes a singleton boundary cell. Each singleton has exactly one boundary edge deleted, chosen in the order north, west, east, south among available boundary edges. The four elbow symbols and their arms define the internal deletions uniquely. Figure~\ref{fig:encoding} shows the tile convention.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=6mm,y=-6mm]
\foreach \name/\dx/\dy/\ex/\ey/\col/\shiftx in {N/0/-1/1/0/tileA/0,E/1/0/0/1/tileB/4,S/0/1/-1/0/tileC/8,W/-1/0/0/-1/tileD/12}{
\begin{scope}[shift={(\shiftx,0)}]
\fill[\col] (0,0) rectangle (1,1);\fill[\col] (\dx,\dy) rectangle ++(1,1);\fill[\col] (\ex,\ey) rectangle ++(1,1);
\draw[muted] (0,0) rectangle (1,1);\draw[muted] (\dx,\dy) rectangle ++(1,1);\draw[muted] (\ex,\ey) rectangle ++(1,1);
\node at (.5,.5){\texttt{\name}};
\node at ({\dx+.5},{\dy+.5}){\texttt{.}};\node at ({\ex+.5},{\ey+.5}){\texttt{.}};
\end{scope}}
\begin{scope}[shift={(16,0)}]\fill[hole] (0,0) rectangle (1,1);\draw[muted] (0,0) rectangle (1,1);\node at (.5,.5){\texttt{o}};\end{scope}
\end{tikzpicture}
\caption{Elbow encoding, with singleton at right. The shared edges between the elbow and the two arm cells are deleted. The displayed cell outlines indicate the encoding, not the retained grid.}\label{fig:encoding}
\end{figure}

\subsection{Expansion and locality}
For each residue $r\in\{0,1,2,3,4,5\}$, let $M_r$ be the square symbol matrix printed in Appendix~\ref{app:templates}, with positive margins $(a_r,b_r)$ and side $m_r=a_r+6+b_r$. The same margins are used on both axes. Each row is split into a prefix of length $a_r$, a word of length six, and a suffix of length $b_r$. Repeat each middle word $q$ times, then repeat the six middle rows $q$ times, for any integer $q\ge1$. Denote the expanded matrix by $M_r(q)$; its side is
\begin{equation}\label{eq:expand}
 n=a_r+6q+b_r.
\end{equation}
More formally, if $a=a_r$, $b=b_r$ and $n=a+6q+b$, define the index map
\[
 f_q(i)=\begin{cases}
 i,&0\le i<a,\\
 a+((i-a)\bmod6),&a\le i<a+6q,\\
 i-6(q-1),&a+6q\le i<n.
 \end{cases}
\]
Then $M_r(q)[y,x]=M_r[f_q(y),f_q(x)]$. This equation is also a direct construction algorithm for any order covered by a periodic family.

\begin{lemma}[Locality of the expansion]\label{lem:periodic}
Every rectangular window of at most five consecutive cell positions in either direction in $M_r(q)$, together with its incidences with the outer boundary, occurs in $M_r(2)$ for any $q\ge1$.
\end{lemma}
\begin{proof} \enlargethispage{\baselineskip}
In one coordinate, a window of at most five positions cannot meet both fixed margins, since the band between them has at least six positions. A window confined to one margin is identical in the corresponding margin of the two-period word. One crossing the left or right seam occurs at the respective seam of the two-period word, since the initial and terminal six-letter blocks agree with those of any expansion. A window confined to the middle band starts at one of six phases; the same phase in the first period of the two-period word accommodates the whole window. All matches preserve whether the window meets the outside boundary, since the margins are nonempty. Select these matches independently on each axis and take their Cartesian product. The index maps agree on all selected positions, hence the symbol windows coincide.
\end{proof}

\begin{proposition}[Finite checks imply uniform validity]\label{prop:localchecks}
Suppose $M_r(2)$ gives a partition into L-trominoes and boundary singletons satisfying Lemma~\ref{lem:suff}, and every singleton in $M_r$ has both its row index and its column index in the non-repeated margins. Then the same is true of $M_r(q)$ for every $q\ge1$, with the same number of singletons.
\end{proposition}
\begin{proof}
Each elbow's arms are at distance one, so inadmissible arms leaving the board, overlaps or uncovered cells can be detected in a window of at most three positions in each coordinate, including boundary incidences. The condition that dots are arm cells and elbow cells are not arms of other tiles is checked in the same windows. A singleton off the boundary is also a local violation. Once these tests pass, a complementary pair is detected by its two elbows and arms within the $2\times3$ or $3\times2$ block they occupy. A run of five consecutive retained edges on an interior horizontal line is determined by the symbols of the cells immediately above and below these edges: a $2\times5$ window. The vertical case uses a $5\times2$ window. In each case any failure in an arbitrary expansion would appear in the two-period prototype by Lemma~\ref{lem:periodic}. Since no singleton occurs in a repeated row or column, the singleton count is unchanged. This proves the assertion.
\end{proof}

\section{The six finite certificates}\label{sec:checks}
The following table identifies the explicit matrices. The six smallest expansions $M_r(1)$ start at the displayed orders. Every positive order below the start of its residue class belongs to $\{1,2,\ldots,10,14\}$; these eleven cases have explicit base matrices in Appendix~\ref{app:bases}.
\begin{center}
\small
\begin{tabular}{crrrrrrr}\toprule
$r$ & $a_r$ & $b_r$ & First $n$ & Prototype $n$ & $e$ & $d$ at prototype & $2\times3$ windows$^{\ast}$\\\midrule
0&3&3&12&18&3&217&544\\
1&3&4&13&19&4&242&612\\
2&7&7&20&26&1&451&1200\\
3&4&5&15&21&3&295&760\\
4&3&7&16&22&1&323&840\\
5&2&3&11&17&4&194&480\\\bottomrule
\end{tabular}
\end{center}
\vspace{-3mm}
{\small $^{\ast}$Both orientations counted. Each prototype has maximum interior retained run four in both directions.}\par

\subsection{Verification procedure}
The following finite verification constitutes the data-dependent part of the proof. It applies to each two-period prototype and each base matrix. All indices are zero-based. One need not invoke a search or optimization algorithm.
\begin{enumerate}\setlength{\itemsep}{1pt}
\item Decode the elbow symbols into triples of cell coordinates. Check that each arm is a dot, all cells are covered exactly once, and each singleton is on the boundary. Assign a distinct identifier to each tile and singleton.
\item Mark as deleted the shared edges of cells with the same tile identifier, plus the prescribed exterior edge of each singleton. Check $e=e(n)$ and count the deletions; by the partition this count is~\eqref{eq:cost}.
\item For each interior horizontal and vertical grid line, check that every consecutive length-five window contains a deletion.
\item For each $2\times3$ or $3\times2$ cell block, check that it is not the union of two complete L-trominoes. Equivalently, reject a block having exactly two distinct tile identifiers, neither a singleton, because each such tile has exactly three cells.
\end{enumerate}
For a prototype of side $N$, there are $2(N-1)\max(N-4,0)$ run windows and $2(N-1)(N-2)$ complementary-pair windows. The tests are performed on the printed matrices rather than on data inferred from the claimed formula. \\Both supplied implementations pass every test. The second also checks $M_r(1)$ and independently reconstructs the deletions from tile membership in the companion JSON matrices. Appendix~\ref{app:ledger} records the finite ledger. All singleton symbols in the templates have both their row and column indices in the non-repeated margins.

\subsection{Completion of the proof of Theorem~\ref{thm:main}}
For $n$ preceding its class's periodic start, the base matrix yields a valid partition with $e(n)$ singletons, so Lemma~\ref{lem:suff} gives a rectangle-eliminating set of size $(2n^2+e(n))/3$. All other orders are covered by~\eqref{eq:expand}. By Proposition~\ref{prop:localchecks}, the six checked prototypes provide the same valid partition and local conditions at every expansion size. Their constant singleton counts equal $e(n)$ within their classes, and Lemma~\ref{lem:suff} and~\eqref{eq:cost} establish the upper bound. This equals the necessary bound of Propositions~\ref{prop:lower} and \ref{prop:odd}, including $n=1$. The theorem follows.\hfill$\square$

\section{Consequences and scope}
The three quadratic branches correspond to one, three or four boundary singletons in the constructions; modulo six describes their arithmetic eligibility. In particular, the additive error over $2n^2/3$ is $1/3$, $1$ or $4/3$ and is bounded independently of order. The formula yields, for $n\ge2$,
\begin{equation}\label{eq:recurrence}
 a(n+6)-a(n)=8n+24.
\end{equation}
For $n=1$ this difference has the additional unit due to the exception in~\eqref{eq:e}. These identities follow from the construction theorem, not from interpolation of a finite table.

The first thirty values are
\begin{center}\small
\begin{tabular}{r|rrrrrrrrrr}
$n$ &1&2&3&4&5&6&7&8&9&10\\
$a(n)$&1&3&7&11&18&25&34&43&55&67\\\midrule
$n$&11&12&13&14&15&16&17&18&19&20\\
$a(n)$&82&97&114&131&151&171&194&217&242&267\\\midrule
$n$&21&22&23&24&25&26&27&28&29&30\\
$a(n)$&295&323&354&385&418&451&487&523&562&601
\end{tabular}
\end{center}
The first twelve values agree with Gardner and the immediate case $a(1)=1$. Our earlier computations covered orders 13 through 30. The present proof uses uniform constructions rather than those earlier witnesses. Both verification programs enumerate all outlines for $1\le n\le42$: each checks $7{,}343{,}798$ perimeters, with none surviving. This audit is supplementary, not the proof of the infinite result.

The general $n\times m$ problem remains outside this theorem. A variable-length generalization, whose first column is $a(n)$, is currently in preparation (unpublished OEIS draft A403514). Square-only and cube-boundary elimination likewise concern different target families.

\paragraph{Reproducibility and provenance.} The templates were found by computer-assisted search in dialogue with \textbf{ChatGPT}. The printed matrices constitute the finite input to the proof. Run the supplied standard-library programs under Python 3.8+ (without optimization):
\begin{verbatim}
python3 A178464_six_residue_classes.py --audit
python3 verify_independent.py --audit
\end{verbatim}
The first contains the matrices; the second reads \texttt{templates.json}. Neither uses a search solver. The package includes the logs and a thirty-term b-file.

\paragraph{Literature access.} Gardner's cited pages, Reid's obstruction and Clarke's manuscript were examined. The discussion of Dreyer--Biedl and Niu--Tang relies on abstracts, bibliographic records and accessible publisher excerpts. No claim of historical priority is made here.

\clearpage
\appendix
\setlength{\parindent}{0pt}
\section{Periodic matrices}\label{app:templates}
\small The fixed margins are the first $a$ and last $b$ rows and columns. Repeat the middle six in both axes. Each \texttt{o} opens to the exterior along one of its boundary edges (at corners use north, then west, then east, then south). All other deleted edges are the two arms of every indicated elbow.\normalsize\par

\bigskip

\begin{minipage}[t]{.48\linewidth}\textbf{Class 0: $a=3,\ b=3$}\par\smallskip
{\small\ttfamily\begin{tabular}{@{}l@{}}
E.E|..SE.E|..S\\
...|E.....|E..\\
.N.|..S.N.|..S\\
N..|.S.N..|.S.\\
..W|..E..W|...\\
N..|W...S.|W.W\\
E.E|.N...E|..S\\
...|E..W..|E..\\
.N.|..S.N.|..S\\
N..|.S.N..|.S.\\
..W|.....W|..o\\
N..|W.WN..|Woo\\
\end{tabular}}\end{minipage}
\hfill\begin{minipage}[t]{.48\linewidth}\textbf{Class 1: $a=3,\ b=4$}\par\smallskip
{\small\ttfamily\begin{tabular}{@{}l@{}}
E..|S.SE..|S.So\\
.E.|....E.|....\\
o..|.W.S..|.W.W\\
E.N|..S..N|...S\\
..S|.S..W.|.W..\\
E..|..E..W|..W.\\
...|W..E..|W..W\\
.N.|.N..E.|.N..\\
N..|N..S..|N..W\\
o.N|..S..N|...S\\
.W.|.S..W.|.W..\\
..W|.....W|..W.\\
N..|W.WN..|Wo.W\\
\end{tabular}}\end{minipage}
\medskip
\par\vspace{9mm}\begin{minipage}[t]{.48\linewidth}\textbf{Class 2: $a=7,\ b=7$}\par\smallskip
{\small\ttfamily\begin{tabular}{@{}l@{}}
E..S.SE|..S.SE|..SE..S\\
.E.....|E.....|E...E..\\
....W.S|...W.S|.E....o\\
N.N.E..|.N.E..|...N.N.\\
E.E....|W.S...|W.N...S\\
...E.N.|.S..N.|.W..W..\\
.N...SE|...W.E|..W..W.\\
N...S..|E...W.|E..W..W\\
..W...S|..N..S|.E..N..\\
N..WE..|.N.E..|...N..W\\
E.E....|W.S...|W.N...S\\
...E.N.|.S..N.|.W..W..\\
.N...SE|...W.E|..W..W.\\
N...S..|E...W.|E..W..W\\
..W..E.|..N.E.|.E..N..\\
N..W...|SN....|S..N..W\\
E..SN..|.E.N..|..N...S\\
.E....W|...S.W|.N..W..\\
....W..|N.....|N....W.\\
N.N..WN|..W.WN|..WN..W\\
\end{tabular}}\end{minipage}
\hfill\begin{minipage}[t]{.48\linewidth}\textbf{Elbow key}\par\smallskip
\begin{tikzpicture}[x=6mm,y=-6mm,line width=.5pt]
\filldraw[fill=pale,draw=teal] (1,1) rectangle ++(1,1);
\filldraw[fill=pale,draw=teal] (1,0) rectangle ++(1,1);
\filldraw[fill=pale,draw=teal] (2,1) rectangle ++(1,1);
\node[font=\bfseries\ttfamily] at (1.5,1.5){N};
\filldraw[fill=pale,draw=teal] (5,1) rectangle ++(1,1);
\filldraw[fill=pale,draw=teal] (6,1) rectangle ++(1,1);
\filldraw[fill=pale,draw=teal] (5,2) rectangle ++(1,1);
\node[font=\bfseries\ttfamily] at (5.5,1.5){E};
\filldraw[fill=pale,draw=teal] (1,5) rectangle ++(1,1);
\filldraw[fill=pale,draw=teal] (1,6) rectangle ++(1,1);
\filldraw[fill=pale,draw=teal] (0,5) rectangle ++(1,1);
\node[font=\bfseries\ttfamily] at (1.5,5.5){S};
\filldraw[fill=pale,draw=teal] (5,5) rectangle ++(1,1);
\filldraw[fill=pale,draw=teal] (4,5) rectangle ++(1,1);
\filldraw[fill=pale,draw=teal] (5,4) rectangle ++(1,1);
\node[font=\bfseries\ttfamily] at (5.5,5.5){W};
\end{tikzpicture}\par\smallskip
The letter is placed at the elbow cell. Each tile covers that cell and both neighboring arm cells.\end{minipage}
\clearpage
\subsection*{Periodic matrices (continued)}

\bigskip

\begin{minipage}[t]{.48\linewidth}\textbf{Class 3: $a=4,\ b=5$}\par\smallskip
{\small\ttfamily\begin{tabular}{@{}l@{}}
E.oE|.E..SE|.E..S\\
..S.|...S..|...S.\\
E...|N....S|N....\\
...W|..W.S.|..W.W\\
.N..|N..S..|N...S\\
N..N|.E...N|..W..\\
E.N.|..E.N.|.S.W.\\
..S.|W..E..|S...W\\
E...|.W...S|..N..\\
...W|..W.S.|.N..W\\
.N..|N..S..|N.E.o\\
N..W|.E...W|....S\\
E...|W.E...|WN...\\
..N.|....N.|...W.\\
oN..|WN.N..|WN..W\\
\end{tabular}}\end{minipage}
\hfill\begin{minipage}[t]{.48\linewidth}\textbf{Class 4: $a=3,\ b=7$}\par\smallskip
{\small\ttfamily\begin{tabular}{@{}l@{}}
.o.|SE.E..|SE.E..S\\
N..|.....S|.....S.\\
..W|E.N...|E.N....\\
N..|..S.W.|..S.W.W\\
E.N|...E.N|...E..S\\
.E.|.W..E.|.W..E..\\
...|S.N...|S.N...S\\
N..|.N...S|.N...S.\\
..W|E..W..|E..W...\\
N..|..S.W.|..S.W.W\\
E.N|...E.N|...E..S\\
.E.|.W..E.|.W..E..\\
...|S.N...|S.N...S\\
N..|.N...S|.N...S.\\
..W|...W..|...W...\\
N..|WN..W.|WN..W.W\\
\end{tabular}}\end{minipage} \medskip
\par\vspace{9mm}\begin{minipage}[t]{.48\linewidth}\textbf{Class 5: $a=2,\ b=3$}\par\smallskip
{\small\ttfamily\begin{tabular}{@{}l@{}}
E.|.S.SE.|.So\\
..|S.....|S..\\
E.|..W.E.|..W\\
.E|...W.E|..S\\
..|.N..S.|E..\\
N.|N.E...|..S\\
E.|.S...W|.S.\\
..|S..N..|S..\\
.S|..W..S|..W\\
o.|...W..|..o\\
o.|WN..W.|WN.\\
\end{tabular}}\end{minipage}
\hfill\begin{minipage}[t]{.48\linewidth}\textbf{Fixed check totals}\par\smallskip
\small\begin{tabular}{rrr}\toprule Class & Max run H/V & Pair windows\\\midrule
0&4/4&544\\
1&4/4&612\\
2&4/4&1200\\
3&4/4&760\\
4&4/4&840\\
5&4/4&480\\
\bottomrule\end{tabular}\par\smallskip
All $2\times3$ and $3\times2$ cell blocks on the six two-period prototypes are tested for membership in exactly two L-tiles. There are no such blocks. The companion Python verifier checks all cells, all runs, and the complete list of these windows without an optimizer.\end{minipage}
\clearpage
\section{Finite base matrices}\label{app:bases}
These eleven explicit boards cover the orders not generated with $q\ge1$. Use the same elbow and singleton conventions.\par\smallskip

\bigskip

\begin{minipage}[t]{.30\linewidth}\textbf{$n=1,\ a(n)=1$}\par{\small\ttfamily
\begin{tabular}{@{}l@{}}
o\\\end{tabular}}\end{minipage}
\hfill
\begin{minipage}[t]{.30\linewidth}\textbf{$n=2,\ a(n)=3$}\par{\small\ttfamily\begin{tabular}{@{}l@{}}
.o\\
N.\\\end{tabular}}\end{minipage}
\hfill
\begin{minipage}[t]{.30\linewidth}\textbf{$n=3,\ a(n)=7$}\par{\small\ttfamily\begin{tabular}{@{}l@{}}
E.o\\
..o\\
oN.\\\end{tabular}}\end{minipage}
\par\vspace{4mm}
\medskip
\begin{minipage}[t]{.30\linewidth}\textbf{$n=4,\ a(n)=11$}\par{\small\ttfamily\begin{tabular}{@{}l@{}}
.S.S\\
o...\\
..W.\\
N..W\\\end{tabular}}\end{minipage}
\hfill
\begin{minipage}[t]{.30\linewidth}\textbf{$n=5,\ a(n)=18$}\par{\small\ttfamily\begin{tabular}{@{}l@{}}
.oo.o\\
N..W.\\
E...W\\
..N..\\
oN..W\\\end{tabular}}\end{minipage}
\hfill
\begin{minipage}[t]{.30\linewidth}\textbf{$n=6,\ a(n)=25$}\par{\small\ttfamily\begin{tabular}{@{}l@{}}
o.E..S\\
.W..S.\\
o..S..\\
.W...W\\
..W.E.\\
N..W.o\\\end{tabular}}\end{minipage}
\par\vspace{4mm}
\medskip
\begin{minipage}[t]{.30\linewidth}\textbf{$n=7,\ a(n)=34$}\par{\small\ttfamily\begin{tabular}{@{}l@{}}
oo.E..S\\
..W..S.\\
N...S..\\
..W...W\\
N..W..S\\
.S..W..\\
o.N..Wo\\\end{tabular}}\end{minipage}
\hfill
\begin{minipage}[t]{.30\linewidth}\textbf{$n=8,\ a(n)=43$}\par{\small\ttfamily\begin{tabular}{@{}l@{}}
.o.SE..S\\
N.....S.\\
..W..S..\\
N..W...W\\
E...W..S\\
..N..W..\\
.N....W.\\
N..WN..W\\\end{tabular}}\end{minipage}
\hfill
\begin{minipage}[t]{.30\linewidth}\textbf{$n=9,\ a(n)=55$}\par{\small\ttfamily\begin{tabular}{@{}l@{}}
E.oE.E..S\\
..S...E..\\
E...N...S\\
...W.S.S.\\
.N.E.....\\
N.....W.W\\
o.N.N...S\\
.N....W..\\
N..WN..Wo\\\end{tabular}}\end{minipage}
\par\vspace{4mm}
\medskip
\begin{minipage}[t]{.30\linewidth}\textbf{$n=10,\ a(n)=67$}\par{\small\ttfamily\begin{tabular}{@{}l@{}}
E..SE..S.S\\
..S..E....\\
.S.E....W.\\
o....SN..W\\
E.N....S.S\\
..S.W.S...\\
E...E...W.\\
...W.E...W\\
.N.....N..\\
N..WN.N..W\\\end{tabular}}\end{minipage}
\hfill
\begin{minipage}[t]{.30\linewidth}\textbf{$n=14,\ a(n)=131$}\par{\small\ttfamily\begin{tabular}{@{}l@{}}
E.E..SE.E..So.\\
...E.....E...W\\
.N...S.N..E..S\\
N...S.N..S..S.\\
..W...S.S..S..\\
N..WE....E...W\\
E..S...W..E..S\\
.E...N..N...S.\\
....W..W.S.S..\\
N.N..N.E.....W\\
E..SN.....W..S\\
.E....W.N..W..\\
....W..N....W.\\
N.N..WN..WN..W\\\end{tabular}}\end{minipage}
\hfill
\par\smallskip
\clearpage
\section{Prototype atlas}\label{app:atlas}
Each board below is the two-period expansion. Dark lines are retained edges. The colored cells mark the singleton boundary openings; all other cells belong to L-trominoes. The displayed retained-edge sets are generated directly from the two-period symbol matrices.\par\smallskip

\bigskip

\begin{minipage}[t]{.48\linewidth}\centering\textbf{Class 0: $n=18,\ d=217$}\par\smallskip
%
\par\smallskip
{\small $e=3$, max. retained interior run $=4$}\end{minipage}
\hfill
\begin{minipage}[t]{.48\linewidth}\centering\textbf{Class 1: $n=19,\ d=242$}\par\smallskip
%
\par\smallskip
{\small $e=4$, max. retained interior run $=4$}\end{minipage}
\par\vspace{3mm}
\medskip
\begin{minipage}[t]{.48\linewidth}\centering\textbf{Class 2: $n=26,\ d=451$}\par\smallskip
%
\par\smallskip
{\small $e=1$, max. retained interior run $=4$}\end{minipage}
\hfill
\begin{minipage}[t]{.48\linewidth}\centering\textbf{Class 3: $n=21,\ d=295$}\par\smallskip
%
\par\smallskip
{\small $e=3$, max. retained interior run $=4$}\end{minipage}
\par\vspace{3mm}
\medskip
\begin{minipage}[t]{.48\linewidth}\centering\textbf{Class 4: $n=22,\ d=323$}\par\smallskip
%
\par\smallskip
{\small $e=1$, max. retained interior run $=4$}\end{minipage}
\hfill
\begin{minipage}[t]{.48\linewidth}\centering\textbf{Class 5: $n=17,\ d=194$}\par\smallskip
%
\par\smallskip
{\small $e=4$, max. retained interior run $=4$}\end{minipage}
\par\vspace{3mm}
\clearpage
\section{Finite verification ledger}\label{app:ledger}
\small The six two-period prototypes are the load-bearing periodic tests. The table below gives the number of cells, interior length-five run windows and complementary-pair windows checked by the independent implementation; there were no failures. All eleven base matrices were also directly checked against every possible perimeter.\par
\medskip
\begin{center}\begin{tabular}{rrrrrr}\toprule
Class & Prototype & Cells & Run windows & Pair windows & Deletions\\\midrule
0&18&324&476&544&217\\
1&19&361&540&612&242\\
2&26&676&1100&1200&451\\
3&21&441&680&760&295\\
4&22&484&756&840&323\\
5&17&289&416&480&194\\
\bottomrule\end{tabular}\end{center}
\medskip
\begin{center}\begin{tabular}{rrrrr}\toprule
Base order & Singletons & Deleted edges & Perimeters & Survivors\\\midrule
1&1&1&1&0\\
2&1&3&9&0\\
3&3&7&36&0\\
4&1&11&100&0\\
5&4&18&225&0\\
6&3&25&441&0\\
7&4&34&784&0\\
8&1&43&1296&0\\
9&3&55&2025&0\\
10&1&67&3025&0\\
14&1&131&11025&0\\
\bottomrule\end{tabular}\end{center}
\medskip
For independent reproduction, the accompanying verification logs give the per-order output of both implementations, including the additional direct rectangle audits. The matrices of Appendices~\ref{app:templates} and \ref{app:bases} are sufficient to reproduce the proof's finite tests without the search program.\par
\end{document}